\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.02in,letterpaper]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Jouni Helminen},pdftitle={Differential transcendence of the anisotropic square-lattice Ising susceptibility}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\artanh}{artanh}
\begin{document}
\begin{center}
{\LARGE\bfseries Differential transcendence of the anisotropic\\[2pt]
square-lattice Ising susceptibility\par}
\vspace{7pt}Jouni Helminen\\[2pt]
{\small Independent Researcher \quad December 2026}
\end{center}

\begin{abstract}
Fix the positive horizontal and vertical exchange energies of the zero-field square-lattice Ising model. Below the transition the full magnetic susceptibility satisfies no algebraic differential equation in inverse temperature whenever the ratio of the energies is irrational. Above the transition we prove the result for every transcendental ratio. In the anisotropic form-factor expansion, each new particle number contributes a simple pole to a Taylor coefficient at roots of unity where all earlier coefficients are regular. We use the increasing number of these poles to prove joint algebraic independence of all mixed derivatives of the two phase germs in dual coordinates. Distinct Dirichlet exponents give the low-temperature fixed-ratio result.
\end{abstract}

Let $J,J'>0$ be the exchange energies and write $K=\beta J$, $K'=\beta J'$. The reduced susceptibility is the sum over the plane of the connected spin correlation,
\[
  \beta^{-1}\chi_\pm
  =\sum_{r\in\Z^2}\big(\langle\sigma_0\sigma_r\rangle-
                                  \langle\sigma_0\rangle^2\big).
\]
Below the transition take the plus state. The subscript $+$ denotes the high-temperature phase and $-$ the low-temperature phase. Define $\beta_c$ by $\sinh(2\beta_cJ)\sinh(2\beta_cJ')=1$. A function is \emph{differentially transcendental} in $t$ when its successive derivatives, including the function itself, are algebraically independent over $\C(t)$.

\begin{theorem}\label{t:main}
Put $a=J'/J$. If $a$ is irrational, $\chi_-$ is differentially transcendental in $\beta$ on every nonempty open subinterval of $(\beta_c,\infty)$. If $a$ is transcendental over $\Q$, the same holds for $\chi_+$ on every nonempty open subinterval of $(0,\beta_c)$.
\end{theorem}

In particular the low-temperature conclusion holds at $a=\sqrt2$. Guttmann and Enting identified the formation of new section poles in the anisotropic susceptibility~\cite{GE}. Orrick, Nickel, Guttmann and Perk (ONGP) described their connection to the particle expansion and to a criterion for non-D-finiteness~\cite[\S3.2]{ONGP}. Bousquet-M\'elou and Rechnitzer proved a related restriction on the accumulation of section poles for series satisfying a linear differential equation in the expansion variable~\cite[Lemma~9]{BMR}. We use the exact Ising integrals to exclude nonlinear differential equations at the fixed physical ratios above (the isotropic specialization $a=1$, studied by Guttmann, Jensen, Maillard and Pantone~\cite{GJMP}, lies outside the fixed-ratio specialization argument here and requires a separate boundary-arc analysis).

\section{Physical form factors and their first coefficients}

Set $s=\sinh(2K)$, $s'=\sinh(2K')$, $c=\cosh(2K)$ and $c'=\cosh(2K')$. In ONGP's conventions $k=ss'$ above the transition and $k=(ss')^{-1}$ below it, and $\cot\alpha=\sqrt{s'/s}$~\cite[(1.6), (2.9)]{ONGP}. Their formulas (1.9), (1.10) and (3.13) are
\begin{equation}\label{eq:phases}
 \beta^{-1}\chi_+=k^{-1/2}(1-k^2)^{1/4}
                  \sum_{\ell=0}^\infty\widehat\chi^{(2\ell+1)},\qquad
 \beta^{-1}\chi_-=(1-k^2)^{1/4}
                  \sum_{\ell=1}^\infty\widehat\chi^{(2\ell)},
\end{equation}
\[
 \widehat\chi^{(j)}
 =\frac{\cot^j\alpha}{j!}
   \int_{-\pi}^{\pi}\frac{\dd\omega_1}{2\pi}\cdots
   \int_{-\pi}^{\pi}\frac{\dd\omega_{j-1}}{2\pi}
   \left(\prod_{n=1}^j\frac1{\sinh\gamma_n}\right)
   \left(\prod_{1\le i<l\le j}h_{il}\right)^2
   \frac{1+\prod_{n=1}^j x_n}{1-\prod_{n=1}^j x_n}.
\]
Here $\sum\omega_i=0\bmod 2\pi$, $x_i=e^{-\gamma_i}$, and the real branch has $\gamma_i>0$. The relations used below are ONGP (3.14)--(3.16), (3.19) and (3.20), with the dispersion written in $s,s'$:
\begin{equation}
 \cosh\gamma_i=\frac{cc'-s'\cos\omega_i}{s},\qquad
 h_{il}=\cot\alpha\frac{\sin((\omega_i-\omega_l)/2)}
                            {\sinh((\gamma_i+\gamma_l)/2)}
     =\frac{2\sqrt{x_i x_l}\,\cot\alpha\sin((\omega_i-\omega_l)/2)}
             {1-x_i x_l}.
 \label{eq:kernel}
\end{equation}
Let $F_\pm(x,z)$ be $\beta^{-1}\chi_\pm$ in the following respective coordinates, with $S_t=2t/(1-t^2)$ and $C_t=(1+t^2)/(1-t^2)$:
\[
\begin{array}{c|cc|cc}
 & x & z & s & s'\\ \hline
 + & \tanh K & \tanh K' & S_x & S_z\\
 - & e^{-2K'} & e^{-2K} & 1/S_z & 1/S_x
\end{array}
\]
Both kernels then have $k=S_x S_z$, $\cot^2\alpha=S_z/S_x$ and $\cosh\gamma_i=B_i/S_x$, where $B_i=C_x C_z-S_z\cos\omega_i$. The common variables compare the two phases at dual couplings. Write $F_{\pm,j}$ for each summand with its physical prefactor in \eqref{eq:phases}, and put
\[
 N_j=(j^2-1)/2\quad(j\text{ odd}),\qquad
 N_j=j^2/2\quad(j\text{ even}).
\]

\begin{lemma}[Particle sections]\label{l:poles}
Each physical series converges normally near $(x,z)=(0,0)$. Every coefficient $[z^n]F_{\pm,j}$ is rational in $x$ over $\Q$, with possible finite poles only at $0,\pm1$ and the roots of $x^j=1$. It vanishes for $n<N_j$, and
\begin{equation}
[z^{N_j}]F_{\pm,j}=
\begin{cases}2^{j-1},&j\ {\rm odd},\\2^j,&j\ {\rm even}\end{cases}
\ \left(\frac{x}{1-x^2}\right)^{N_j}\frac{1+x^j}{1-x^j}.
\label{eq:leading}
\end{equation}
\end{lemma}

\begin{proof}
Put $R_i=\sqrt{B_i^2-S_x^2}$ with value $1$ at the origin. Then
$x_i=S_x/(B_i+R_i)$ and $1/\sinh\gamma_i=S_x/R_i$.
On a sufficiently small complex bidisk, $R_i$ and $B_i+R_i$ are uniformly bounded away from zero and $|x_i|<1/2$, independently of the angles. In \eqref{eq:kernel}, $h_{il}^2$ has a factor $k$ with a bounded holomorphic quotient. The one-body factors with $\cot^j\alpha$ give $k^{j/2}\prod R_i^{-1}$. Thus $F_{\pm,j}$ has a factor $k^{N_j}$ with quotient bounded by $C^{j^2}/j!$, including the geometric factor and $(1-k^2)^{1/4}$. Shrinking the bidisk proves normal convergence. In particular every section $[z^n]F_\pm$ is a finite sum.

To locate its poles, expand a fixed sector at $z=0$. There $x_i=x$ and $R_i=1$. Solving $x_i+x_i^{-1}=2B_i/S_x$ coefficient by coefficient divides by $1-x^{-2}$. The resulting coefficients are trigonometric polynomials with rational functions of $x$ as coefficients, regular except possibly at $0,\pm1$. The same holds for the factors $1/\sinh\gamma_i=2x_i/(1-x_i^2)$ and the pair denominators. The geometric denominator has constant term $1-x^j$. The fourth root $(1-k^2)^{1/4}$ has its binomial expansion at $k=0$. Squaring the sines gives rational Fourier coefficients in the angle characters. Integration on the constrained torus retains the characters trivial there, which preserves the rational coefficient field and pole set.

At $z=0$ the quotient $h_{il}^2/k$ reduces to $\sin^2((\omega_i-\omega_l)/2)$. The angular average of their product is $j!/4^{\binom j2}$. Indeed the squared absolute Vandermonde is invariant under simultaneous rotation, so its average on the subtorus $\sum\omega_i=0$ equals that on the full torus. Expanding the two determinants leaves $j!$ equal pairs of permutations. Since $[z]k=2S_x$, substitution gives \eqref{eq:leading}.
\end{proof}

For a check on both normalizations, at $j=2$ the leading coefficient is
$4x^2(1+x^2)/(1-x^2)^3$. This is also $4\sum_{l\ge1} l^2 x^{2l}$, the variance contribution from one row of $l$ reversed spins, whose magnetization changes by $-2l$. For $j=3$ the residue of the full $[z^4]F_+$ at a primitive cube root $\zeta$ is $-8\zeta/27$, as can be checked directly from Guttmann's enumerated fourth section~\cite{Gsect}.

\begin{lemma}[Analyticity along the real phases]\label{l:physical}
For fixed $J,J'>0$ both reduced susceptibilities are real analytic throughout their respective open intervals in $\beta$.
\end{lemma}
\begin{proof}
Fix a real $\beta_0>0$ away from criticality. The equality
$(cc')^2-(s+s')^2=(1-ss')^2$ gives $A=(cc'-s'-s)/(2s)>0$. Hence
\[
 \sinh^2(\gamma_i/2)=A+\cot^2\alpha\,\sin^2(\omega_i/2).
\]
Hyperbolic addition gives $\sinh((\gamma_i+\gamma_l)/2)\ge
\sinh(\gamma_i/2)+\sinh(\gamma_l/2)>
\cot\alpha\,|\sin((\omega_i-\omega_l)/2)|$. Consequently $|h_{il}|<1$ and $|x_i|<1$ uniformly in all angles by compactness. The strict bounds persist on a common complex neighborhood of $\beta_0$, since $\gamma_i$ has a holomorphic local branch there with $\sinh\gamma_i$ uniformly separated from zero. On this disk there exist $r,\rho\in(0,1)$ bounding $|h_{il}|$ and $|x_i|$, respectively. The geometric ratio is bounded by $(1+\rho)/(1-\rho)$. The $j$th summand is bounded by $C B^j r^{j(j-1)}/j!$, so its sum is holomorphic there.
\end{proof}

\section{A differential obstruction from new poles}

Write $D=\partial_x$ and $E=z\partial_z$. For a finite list of series $f_i(x,z)=\sum_{n\ge0}h_{in}(x)z^n$, call $\xi$ a \emph{new pole for $i$ at $N$} if $h_{iN}$ has a pole there, all $h_{kn}$ with $n<N$ are regular there, and $h_{kN}$ is regular there for $k\ne i$.

\begin{lemma}\label{l:mix}
Suppose all sections $h_{in}$ are rational in $x$. If for each $i$ the number of distinct new poles of $h_{iN}$ is unbounded along a sequence of indices $N$, then all $D^jE^b f_i$ are jointly algebraically independent over $\C(x,z)$.
\end{lemma}
\begin{proof}
Clear denominators and take a nonzero relation $P\in\C[x,z,\boldsymbol Y]$ of minimal total degree in its finitely many jet variables $Y_{ibj}$. Each nonzero formal partial $P_{ibj}$ has nonzero evaluation on the jets by minimality, and at least one exists in characteristic zero. Let $v$ be the least $z$-valuation of these evaluated partials and put $A_{ibj}=[z^v]P_{ibj}(\boldsymbol Y(f))$. At least one $A_{ibj}$ is nonzero. Each is a polynomial over $\C[x]$ in finitely many $D^j h_{kn}$ with $n\le v$, since $E^b$ merely multiplies the $n$th coefficient by $n^b$.

For $N>v$ truncate every $f_i$ below degree $N$ to obtain $\boldsymbol f_{<N}$. Taylor expansion in the jet variables and extraction of $[z^{N+v}]$ give
\begin{equation}
 \sum_{i,b,j} N^b A_{ibj}(x)D^j h_{iN}(x)
 =-[z^{N+v}]P(\boldsymbol Y(\boldsymbol f_{<N})).
 \label{eq:linear}
\end{equation}
Both $D$ and $E$ preserve the ideal $(z^N)$. Thus the quadratic remainder vanishes through degree $N+v$, and the partials at the truncated jets agree with the full partials modulo $z^N$. Their valuations eliminate all sections of index greater than $N$.

Choose an $i$ with an active $A_{ibj}$ and let $J$ be the highest corresponding $j$. At any new pole for $i$ outside the fixed poles of the $A_{kbj}$ the right side of \eqref{eq:linear} is regular. If the pole of $h_{iN}$ has order $d$, the coefficient of $(x-\xi)^{-d-J}$ on the left is a nonzero factor times $\sum_b N^b A_{ibJ}(\xi)$. After a common denominator is cleared, this last combination has degree in $x$ bounded independently of $N$. For infinitely many $N$ it has more zeros than its degree and therefore vanishes identically. Polynomial independence in $N$ forces every $A_{ibJ}=0$, a contradiction.
\end{proof}

\begin{theorem}\label{t:joint}
All ordinary mixed partial derivatives of $F_+$ and $F_-$, including the functions, are jointly algebraically independent over $\C(x,z)$ in the coordinates of Section~1.
\end{theorem}
\begin{proof}
For an odd prime $p$, every primitive $p$th root is a new pole for $F_+$ at $N_p$. By Lemma~\ref{l:poles}, every smaller particle sector is regular there at every coefficient order. The opposite phase has no sector of size $p$, and larger sectors have not entered. At $N_{2p}$, every primitive $(2p)$th root is a new pole for $F_-$ by the same reasoning. In each case there are $p-1$ distinct simple poles. Apply Lemma~\ref{l:mix}. The changes between ordinary $z$-derivatives and Euler derivatives are triangular and invertible over $\C(x,z)$.
\end{proof}

\section{Restriction to a single physical temperature}

\paragraph{Low temperature.}
Write $b=J/J'=1/a$. On this branch $x=e^{-2\beta J'}$ and $z=x^b$. If $b>0$ is irrational, restriction to this curve is injective on holomorphic bivariate germs at $(0,0)$. Indeed the exponents $m+bn$ of a restricted Taylor expansion are distinct and locally finite. For a nonzero expansion, divide by the least power with nonzero coefficient and let $x\downarrow0$. Absolute convergence at a fixed small positive $x$ gives a summable majorant, so the limit is the leading coefficient.

The operator $T=x\partial_x+bz\partial_z$ restricts on this curve to $x\,\dd/\dd x$. The formal coordinates $T^j F_-$ are algebraically independent by Theorem~\ref{t:joint}. To see that the substitution on jet polynomials is injective, set all formal jet variables involving a $z$-derivative to zero. The resulting coordinates are the Euler jets in $x$, an invertible triangular transformation of the pure $x$ jets over $\C(x,z)$. Any equation over $\C(x)$ after restriction would, on clearing its denominators, give a holomorphic bivariate germ vanishing along $z=x^b$. Injectivity gives the forbidden bivariate identity.

\paragraph{High temperature.}
Now $x=\tanh(\beta J)$ and $z=\tanh(a\artanh x)$. Temporarily regard $a$ as a parameter. Put $G(x,a)=F_+(x,\tanh(a\artanh x))$, $L(x)=\artanh x$ on $|x|<1$, and $H_k=[z^k]F_+$. The $a$-sections are
\[
 g_n(x)=[a^n]G=L(x)^n\sum_{k=0}^{n}\big([u^n]\tanh(u)^k\big)H_k(x).
\]
The multiplier of $H_n$ inside the sum is one. On every closed unit-circle arc avoiding $\pm1$ the interior branch of $L$ continues holomorphically, and $L$ is nonzero there because $\tanh L=x$. Thus $g_{N_p}$ has a new simple pole at every primitive $p$th root.

Suppose $G$ satisfies an ordinary $x$-differential equation over $\C(x,a)$. Repeat the minimal-degree argument and \eqref{eq:linear} with $a$ as the expansion variable, a single series, and only $x$-derivatives. The coefficient $A_J$ of the highest active derivative is independent of $N$. It is a polynomial in $x$ and in the derivatives of finitely many $g_n$, $n\le v$. Those sections are products of rational functions and powers of $L$, so $A_J$ continues meromorphically across any of the above arcs. Choose a subarc avoiding the poles of all the finitely many $A_j$. For $N=N_p>v$, taking the leading pole term of \eqref{eq:linear} forces $A_J(\xi)=0$ at each primitive $p$th root $\xi$ in this subarc. These roots accumulate in the open domain of continuation. The identity theorem contradicts $A_J\ne0$.

Finally $G\in\Q[a][[x]]$, by the rational Taylor coefficients of the bivariate germ in Lemma~\ref{l:poles} and $\tanh(a\artanh x)\in x\Q[a][[x]]$. Choose any finite list of distinct monomials in $x,G,DG,\ldots$. Their $x$-coefficient columns are linearly independent over $\C(a)$ by the preceding argument. A finite square minor is therefore a nonzero polynomial in $\Q[a]$. At any transcendental constant $a$ it remains nonzero. Applying this to every finite list proves differential transcendence over $\C(x)$ after specialization, with arbitrary complex coefficients allowed in the equation.

\paragraph{Return to inverse temperature.}
After clearing rational denominators in an alleged equation in $\beta$, its left side is real analytic throughout the relevant phase by Lemma~\ref{l:physical}. Vanishing on an open interval propagates to the whole phase, hence to the germ reached as $\beta\to\infty$ below the transition or $\beta\downarrow0$ above it. In the low-temperature coordinate, $\beta=-\log(x)/(2J')$ and $\dd/\dd\beta=-2J'x\,\dd/\dd x$. In the high-temperature coordinate, $\beta=L(x)/J$ and $\dd/\dd\beta=J(1-x^2)\dd/\dd x$. In each case $\beta(x)$ is differentially algebraic over $\C(x)$, with rational first derivative. The two sets of jets are related by an invertible triangular substitution. An equation for $\chi_\pm$ would make $\beta^{-1}\chi_\pm$ differentially algebraic over $\C(x,\beta(x))$ and hence over $\C(x)$ by transitivity. This contradicts the corresponding germ result and proves Theorem~\ref{t:main}.

\paragraph{Acknowledgments.}
The research and drafting used AI assistance for proof refinement and verification checks.


\begin{thebibliography}{9}
\bibitem{BMR}
M.~Bousquet-M\'elou and A.~Rechnitzer, Lattice animals and heaps of dimers,
\emph{Discrete Math.} \textbf{258} (2002), 235--274.
\href{https://doi.org/10.1016/S0012-365X(02)00352-7}{doi:10.1016/S0012-365X(02)00352-7}.
\bibitem{Gsect}
A.~J. Guttmann, Solvability of some combinatorial problems,
\href{https://algo.inria.fr/seminars/sem96-97/guttmann.html}{Algorithms Seminar, 1996--97}.
\bibitem{GE}
A.~J. Guttmann and I.~G. Enting, Solvability of some statistical mechanical systems,
\emph{Phys.\ Rev.\ Lett.} \textbf{76} (1996), 344--347.
\href{https://doi.org/10.1103/PhysRevLett.76.344}{doi:10.1103/PhysRevLett.76.344}.
\bibitem{ONGP}
W.~P. Orrick, B.~Nickel, A.~J. Guttmann and J.~H.~H. Perk,
The susceptibility of the square lattice Ising model: New developments,
\emph{J.\ Stat.\ Phys.} \textbf{102} (2001), 795--841.
\href{https://arxiv.org/abs/cond-mat/0103074}{arXiv:cond-mat/0103074}.
\bibitem{GJMP}
A.~J. Guttmann, I.~Jensen, J.-M. Maillard and J.~Pantone,
Is the full susceptibility of the square-lattice Ising model a differentially algebraic function?,
\emph{J.\ Phys.\ A} \textbf{49} (2016), 504002.
\href{https://arxiv.org/abs/1607.04168}{arXiv:1607.04168}.
\end{thebibliography}
\end{document}